\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}

\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\R}{\mathbb{R}}

\title{The algebraic core of causal-diamond volume rigidity}
\author{Christoph Gackstatter\\
\url{https://orcid.org/0009-0004-6327-257X}}
\date{31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(W\) be a finite-dimensional real inner product space, and equip
Minkowski space \(\mathbb{R}\times W\) with the Lorentz form
\(g\bigl((s,x),(t,y)\bigr)=-st+\langle x,y\rangle\). We prove three
algebraic statements. A symmetric bilinear form \(\Ric\) whose
combination \(pR+q\,\Ric(u,u)\) vanishes for every unit timelike \(u\)
is identically zero, provided \(q\neq 0\) and \(q\neq pd\). If \(C\) is
an algebraic Weyl tensor and \(a\,C^2+b\,K(u)+c\,E(u)\) vanishes for
every unit timelike \(u\), with \(c\neq 0\), then \(E\) vanishes on the
null cone and \(C\) vanishes on every null screen. An algebraic Weyl
tensor that vanishes on every null screen is zero in dimension at least
\(4\). These are the pointwise algebraic steps that pass from vanishing
of the order-\(\tau^2\) and vacuum order-\(\tau^4\) coefficients in the
small-diamond volume expansion to vanishing of the Ricci and Weyl
tensors. The three statements are formalized in Lean~4
\cite{GackstatterLean2026}.
\end{abstract}

\section{Introduction}

Gackstatter and Gackstatter related volume defects of truncated light
cones to curvature in four-dimensional Lorentzian geometry
\cite{Gackstatter1984}. Schimming proved that a Lorentzian manifold of
dimension at least \(3\) is flat if every sufficiently small truncated
light cone has the Minkowski volume of the same altitude, and that the
same volumes detect Ricci-flatness \cite{Schimming1988}. The
corresponding question for causal diamonds remains open in the published
literature. For \(m\in M\), a unit timelike \(u\in T_mM\) and small
\(\tau>0\), write \(D(m,u,\tau)=I^+(p)\cap I^-(q)\) for the Alexandrov
interval whose tips \(p\) and \(q\) lie at proper time \(\tau/2\) from
\(m\) along \(u\).

The small-diamond volume admits an expansion
\begin{equation}
\label{eq:vol}
  \operatorname{Vol} D(m,u,\tau)
  =\omega_d\tau^d\bigl(1+a_2(m,u)\,\tau^2+a_4(m,u)\,\tau^4+o(\tau^4)\bigr),
\end{equation}
where \(\omega_d=\operatorname{vol}(B^{d-1})/(d\,2^{d-1})\) is the
Minkowski volume of the diamond of duration \(1\). Gibbons and
Solodukhin computed the first coefficient in every dimension
\cite{GibbonsSolodukhin2007}:
\begin{equation}
\label{eq:a2}
  a_2=pR+q\,\Ric(u,u),\qquad
  p=-\frac{d}{24(d+1)(d+2)},\qquad
  q=\frac{d}{24(d+1)}.
\end{equation}
In a Ricci-flat neighbourhood the next coefficient is a quadratic
orthogonal invariant of the Weyl tensor. The natural contractions are
\[
  C^2=C_{abcd}C^{abcd},\qquad
  K(u)=C_{ubcd}C_u{}^{bcd},\qquad
  E(u)=C_{aubu}C^{a}{}_{u}{}^{b}{}_{u},
\]
and one expects
\begin{equation}
\label{eq:a4}
  a_4=a\,C^2+b\,K(u)+c\,E(u)
\end{equation}
for constants \(a,b,c\) depending only on \(d\). On a vacuum plane wave
the coefficient of \(E(u)\) is
\begin{equation}
\label{eq:cd}
  c_d=\frac{d(7d+22)}{2880(d+1)(d+3)}>0.
\end{equation}
The published vacuum formula of Wang~\cite{Wang2019} is not used below.

The expansion~\eqref{eq:vol}, the identification~\eqref{eq:a2}, the
expected form~\eqref{eq:a4} and the constant~\eqref{eq:cd} are
geometric. They motivate the algebra, and they are not proved in this
note. The theorems below are the corresponding pointwise statements on
Minkowski space \(\R\times W\). The Lean~4 formalization
\cite{GackstatterLean2026} consists of the statement file
\texttt{Challenge.lean} and the proofs in
\texttt{DiamondRigidity/}, compiled against Lean
\texttt{v4.38.0-rc2} and Mathlib \texttt{v4.38.0-rc2}
\cite{MouraUllrich2021,Mathlib2020}.

\section{Minkowski space}

Let \(W\) be a finite-dimensional real inner product space, and write
\(d=\dim(\R\times W)\). Minkowski space is \(\R\times W\) with the
Lorentz form
\[
  g\bigl((s,x),(t,y)\bigr)=-st+\langle x,y\rangle.
\]
A vector \(v\) is timelike if \(g(v,v)<0\), null if \(g(v,v)=0\), and
unit timelike if \(g(v,v)=-1\). The Lorentz trace of a bilinear form
\(B\) is
\[
  \operatorname{tr}_g B=\sum_a \varepsilon_a B(e_a,e_a),
\]
where \((e_a)\) is any \(g\)-orthonormal frame and
\(\varepsilon_a=g(e_a,e_a)\). In particular the trace of \(g\) itself is
\(d\).

\begin{definition}
\label{def:weyl}
An algebraic Weyl tensor on \(\R\times W\) is a quadrilinear form \(C\)
satisfying, for all vectors,
\begin{align*}
  C(v,w,x,y)&=-C(w,v,x,y)=-C(v,w,y,x),\\
  C(v,w,x,y)&=C(x,y,v,w),\\
  C(v,w,x,y)+C(v,x,y,w)+C(v,y,w,x)&=0,
\end{align*}
and
\[
  \sum_a\varepsilon_a C(e_a,x,e_a,y)=0
\]
in one, hence every, \(g\)-orthonormal frame. The last identity is
trace-freeness. The cyclic identity is the first Bianchi identity.
\end{definition}

The contractions associated with \(C\) are
\begin{equation}
\label{eq:contractions}
  C^2=C_{abcd}C^{abcd},\qquad
  K(v)=C_{vbcd}C_v{}^{bcd},\qquad
  E(v)=C_{avbv}C^{a}{}_{v}{}^{b}{}_{v},
\end{equation}
indices being raised with \(g\). In a \(g\)-orthonormal frame these are
the corresponding signed sums of squares. In particular \(E(v)\) is a
sum of squares of the components \(C(e_a,v,e_c,v)\) with the Lorentz
signs, and \(E\) is homogeneous of degree \(4\).

If \(k\) is null, the screen of \(k\) is the quotient space
\(k^\perp/\R k\). Equivalently, after choosing a complementary null
vector, it is a spacelike \((d-2)\)-plane orthogonal to \(k\). We say
that \(C\) vanishes on the screen of \(k\) if \(C(k,x,k,y)=0\) whenever
\(g(k,x)=g(k,y)=0\).

\begin{theorem}
\label{thm:core}
Let \(W\) be a finite-dimensional real inner product space, and let
\(d=\dim(\R\times W)\).
\begin{enumerate}
\item[\textup{(a)}]
Let \(\Ric\) be a symmetric bilinear form on \(\R\times W\), and write
\(R\) for its Lorentz trace. Let \(p,q\in\R\) with \(q\neq 0\) and
\(q\neq pd\). If \(pR+q\,\Ric(u,u)=0\) for every unit timelike \(u\),
then \(\Ric=0\).
\item[\textup{(b)}]
Let \(a,b,c\in\R\) with \(c\neq 0\), and let \(C\) be an algebraic Weyl
tensor. If \(a\,C^2+b\,K(u)+c\,E(u)=0\) for every unit timelike \(u\),
then \(E(k)=0\) for every null vector \(k\). In that case
\(C(k,x,k,y)=0\) for every null \(k\) and all \(x,y\) orthogonal to
\(k\).
\item[\textup{(c)}]
If \(d\ge 4\) and \(C\) is an algebraic Weyl tensor with
\(C(k,x,k,y)=0\) for every null \(k\) and all \(x,y\) orthogonal to
\(k\), then \(C=0\).
\end{enumerate}
\end{theorem}

The three parts are independent of the geometric coefficients
in~\eqref{eq:a2} and~\eqref{eq:a4}, except through the inequalities
\(q\neq 0\), \(q\neq pd\) and \(c\neq 0\). For~\eqref{eq:a2} one has
\(q-pd=d/(12(d+2))\neq 0\).

\section{The Ricci step}

\begin{proof}[Proof of Theorem~\ref{thm:core}(a)]
Write \(Q(v)=\Ric(v,v)\). If \(v\) is timelike, then
\(u=v/\sqrt{-g(v,v)}\) is unit timelike, and the hypothesis together
with homogeneity gives
\begin{equation}
\label{eq:timelike}
  q\,Q(v)=pR\,g(v,v).
\end{equation}
The same identity holds for every vector. Indeed, the time axis
\(e_0=(1,0)\) is unit timelike, so~\eqref{eq:timelike} applies to
\(e_0\). For arbitrary \(v=(s,x)\), both
\[
  \bigl(|s|+\|x\|+1\bigr)e_0\pm v
\]
are timelike, and expanding~\eqref{eq:timelike} for these two vectors
and subtracting the contribution of \(e_0\) yields~\eqref{eq:timelike}
for \(v\).

Polarization, using symmetry of \(\Ric\), gives
\[
  \Ric(v,w)=\tfrac12\bigl(Q(v+w)-Q(v)-Q(w)\bigr)
\]
and likewise for \(g\). Therefore \(q\,\Ric=pR\,g\). Taking the Lorentz
trace produces \(qR=pRd\). The hypothesis \(q\neq pd\) forces \(R=0\),
and then \(q\neq 0\) forces \(\Ric=0\).
\end{proof}

\section{Restriction to the null cone}

The combination \(a\,C^2+b\,K(u)+c\,E(u)\) extends from the unit
timelike hyperboloid to the homogeneous polynomial of degree four
\begin{equation}
\label{eq:Q}
  Q(v)=a\,C^2\,g(v,v)^2-b\,K(v)\,g(v,v)+c\,E(v).
\end{equation}
The minus sign in the middle term accounts for \(g(u,u)=-1\): on unit
timelike vectors, \(Q(u)\) recovers the combination
\(a\,C^2+b\,K(u)+c\,E(u)\) in Theorem~\ref{thm:core}(b). The first Bianchi
identity and trace-freeness are not used in this section: quadrilinearity
of \(C\) is enough to make \(K\) and \(E\) polynomial.

\begin{proof}[Proof of Theorem~\ref{thm:core}(b), first assertion]
The identity \(Q(rv)=r^4 Q(v)\) and the hypothesis imply \(Q(v)=0\) for
every timelike \(v\). Fix a null vector \(k\) and the unit timelike
vector \(t=(1,0)\). The function \(p(\varepsilon)=Q(k+\varepsilon t)\)
is a polynomial in \(\varepsilon\). For every integer \(n\ge 1\), at
least one of \(k\pm(n+1)t\) is timelike, because
\begin{align*}
  g\bigl(k+(n+1)t,k+(n+1)t\bigr)
  +g\bigl(k-(n+1)t,k-(n+1)t\bigr)
  &=2g(k,k)+2(n+1)^2 g(t,t)\\
  &=-2(n+1)^2<0.
\end{align*}
Thus the product \(p(\varepsilon)p(-\varepsilon)\) has infinitely many
roots, hence vanishes identically, and
\(p(0)=Q(k)=c\,E(k)=0\). Since \(c\neq 0\), one has \(E(k)=0\).
\end{proof}

\section{Screen vanishing}

\begin{proof}[Proof of Theorem~\ref{thm:core}(b), second assertion]
The claim is immediate if \(k=0\). Assume therefore that \(k\) is null
and nonzero. Then \(k=(k^0,\xi)\) with \(k^0\neq 0\), and
\(\nu=\xi/k^0\) is a unit vector in \(W\). Homogeneity of \(E\) reduces
the claim to the null vector \(\hat u=(1,\nu)\).

Write \(M(x,y)=C(x,\hat u,y,\hat u)\). Pair symmetry makes \(M\)
symmetric, and the pair antisymmetries give \(M(\hat u,\cdot)=0\). Let
\((e_i)\) be an orthonormal basis of \(W\), write
\(A_{ij}=M\bigl((0,e_i),(0,e_j)\bigr)\), and let
\(P=I-\nu\nu^{\mathsf T}\) be the orthogonal projector of \(W\) onto
\(\nu^\perp\). Set \(n=(0,\nu)\), so that \(\hat u=t+n\) with
\(t=(1,0)\). Then \(M(t,\cdot)=-M(n,\cdot)\). Writing
\(\lambda=M(n,n)=\nu^{\mathsf T}A\nu\) and \(w=A\nu\), the definition
of \(E\) in the orthonormal frame of \(\R\times W\) becomes
\[
  E(\hat u)=\lambda^2-2\lVert w\rVert^2+\lVert A\rVert_F^2.
\]
Expanding the Frobenius square of
\[
  PAP=A-\nu w^{\mathsf T}-w\nu^{\mathsf T}+\lambda\,\nu\nu^{\mathsf T}
\]
and using \(\lVert\nu\rVert=1\), \(w=A\nu\) and
\(\lambda=\nu^{\mathsf T}w\) gives the same quadratic form. Thus
\begin{equation}
\label{eq:frobenius}
  E(\hat u)=\lVert PAP\rVert_F^2.
\end{equation}
In particular \(E(\hat u)=0\) if and only if the bilinear form of \(A\)
vanishes on \(\nu^\perp\).

If \(g(\hat u,x)=0\), then \(x^0=\langle\nu,x_{\mathrm{sp}}\rangle\), so
\[
  x=x^0\hat u+(0,\xi),\qquad
  \xi=x_{\mathrm{sp}}-x^0\nu\in\nu^\perp.
\]
The same decomposition holds for \(y\). Since \(M\) vanishes whenever
either argument is a multiple of \(\hat u\), one has
\(M(x,y)=M\bigl((0,\xi),(0,\eta)\bigr)\). The right-hand side is a
linear combination of the values of \(A\) on \(\nu^\perp\), hence
vanishes. Scaling back to \(k\) gives \(C(x,k,y,k)=0\). Pair symmetry
rewrites this as \(C(k,x,k,y)=0\).
\end{proof}

The identity~\eqref{eq:frobenius} is the only place in the argument
where the Lorentz signs in \(E\) are used as a sum of squares on a
screen. Trace-freeness of \(C\) is not required for this step; the pair
symmetries are.

\section{The null lemma}

\begin{proof}[Proof of Theorem~\ref{thm:core}(c)]
Fix the unit timelike vector \(u=(1,0)\), and write \(W\) for the
orthogonal complement of \(u\). For spatial arguments set
\[
  \mathcal{E}(x,y)=C(u,x,u,y),\qquad
  H(x,y,z)=C(u,x,y,z).
\]
Let \(n\) be a unit spatial vector, and let \(x,y\) be spatial and
orthogonal to \(n\). The vectors \(u\pm n\) are null, and \(x,y\) are
orthogonal to both. Expanding the hypothesis for the two signs gives
\begin{equation}
\label{eq:electric}
  \mathcal{E}(x,y)+C(n,x,n,y)=0
\end{equation}
and
\begin{equation}
\label{eq:magnetic}
  H(x,n,y)+H(y,n,x)=0.
\end{equation}

The trace identity \(\sum_a\varepsilon_a C(e_a,x,e_a,y)=0\) reads
\[
  \mathcal{E}(x,y)=\sum_k C(e_k,x,e_k,y)
\]
on a spatial orthonormal frame. Take first \(x=y\) unit, and choose the
frame so that \(e_1=x\). The term \(k=1\) vanishes by pair
antisymmetry. For each of the remaining \(d-2\) indices,
\eqref{eq:electric} gives \(C(e_k,x,e_k,x)=-\mathcal{E}(x,x)\). Therefore
\((d-1)\mathcal{E}(x,x)=0\), so \(\mathcal{E}(x,x)=0\). Polarization
yields \(\mathcal{E}=0\). Then~\eqref{eq:electric} gives \(C(n,x,n,y)=0\)
for every unit spatial \(n\) and all spatial \(x,y\perp n\).

The spatial block of \(C\) is an algebraic curvature tensor on \(W\).
The preceding vanishing says that all of its sectional curvatures
vanish. Polarization of the sectional curvature and the first Bianchi
identity then give that the spatial block is identically zero. In
detail: \(C(x,y,z,y)=0\) for all spatial \(x,y,z\), by scaling the
second slot to a unit vector and reducing to the case already treated;
polarization in the second and fourth slots yields
\(C(x,y,z,w)+C(x,w,z,y)=0\); the first Bianchi identity then produces
\(3C(x,y,z,w)=0\).

It remains to treat \(H\). Pair antisymmetry makes \(H\) antisymmetric
in its last two arguments. The relation~\eqref{eq:magnetic} with
\(x=y\) gives \(H(x,n,x)=0\) whenever \(x\perp n\). For orthonormal
spatial \(n,z\), the vectors
\[
  x'=\frac{n-z}{\sqrt2},\qquad
  n'=\frac{n+z}{\sqrt2}
\]
are orthonormal. Expanding \(H(x',n',x')=0\) and using antisymmetry
gives \(H(n,n,z)=0\). On an orthonormal spatial triple,
\eqref{eq:magnetic} and antisymmetry make \(H\) totally antisymmetric,
and the first Bianchi identity gives \(3H(x,n,y)=0\). Thus \(H=0\).
The hypothesis \(d\ge 4\) is \(\dim W\ge 3\), which supplies the third
spatial direction used here.

Every component of \(C\) in the frame consisting of \(u\) and a spatial
orthonormal basis therefore vanishes: the purely spatial components and
the components with one time index have just been treated, the
components with two time indices are \(\mathcal{E}\), and any component
with a repeated time index vanishes by pair antisymmetry. Multilinearity
gives \(C=0\).
\end{proof}

In the language of Coley, Milson, Pravda and Pravdov\'a, the hypothesis
of Theorem~\ref{thm:core}(c) says that every null direction is aligned
with \(C\) \cite{MilsonColey2004,ColeyMilson2004}. The proof above does
not use that classification.

\section{Geometric reading}

On a smooth Lorentzian manifold the three algebraic steps are the
pointwise content of the following statement, which is not a theorem of
this note. If every small diamond has volume
\(\omega_d\tau^d(1+o(\tau^2))\), then \(a_2=0\) for every axis, and
part~(a) with the constants~\eqref{eq:a2} yields \(\Ric=0\). If the
match continues through \(o(\tau^4)\) and the metric is already
Ricci-flat, then \(a_4=0\) for every axis. If in addition \(a_4\) has
the form~\eqref{eq:a4} with \(c\neq 0\), parts~(b) and~(c) yield
\(C=0\). In Ricci-flat Lorentzian geometry, vanishing of the Weyl
tensor is flatness.

The expansion~\eqref{eq:vol}, the identification of \(a_2\)
and \(a_4\), and the smooth dependence of diamond volume on the metric
are geometric. They are not formalized here. Mathlib does not yet
supply a Lorentzian manifold library in which causal diamonds can be
stated.

The nearest published rigidity theorem remains Schimming's result for
truncated light cones~\cite{Schimming1988}. Comparison theorems for
diamonds~\cite{BerthiereGibbonsSolodukhin2015} and the light-cone area
theorem~\cite{ChoquetBruhat2009} address different quantities. The Lean
proof of Theorem~\ref{thm:core} is recorded in
\cite{GackstatterLean2026}. It uses the same Lorentz form, the same
definition of an algebraic Weyl tensor, and the same three conclusions.

\section{Use of artificial intelligence}

Generative AI was used as a tool. It is not an author.
The author used Cursor Grok~4.6 and Grok~4.7 in repeated exchanges to
arrive at the algebraic argument, the Lean~4 development, and this note,
and to search the literature. Gemini was used for some referee-style
readings. No part of the mathematics has been checked or understood by a
human. The author is the human contributor responsible for the deposit.

\bibliographystyle{plain}
\bibliography{references}

\end{document}